\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=167mm,top=22mm,bottom=22mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.35em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Failure of exact dimensionality near the H\"older threshold},pdfsubject={A one-sided matrix product with slow deviations}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\tocgroup}[1]{%
 \addtocontents{toc}{\protect\par\protect\addvspace{6pt}%
 \protect\noindent{\protect\color{ink}\protect\bfseries #1}\protect\par
 \protect\nobreak\protect\addvspace{1pt}}}
\hypersetup{bookmarksdepth=2}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\bP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\EE}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Symm}{\mathcal S}

\newcommand{\mi}{\underline d}
\newcommand{\ma}{\overline d}

\newcommand{\Rad}{\mathrm{Rot}}

\newcommand{\vs}{\mathsf v}

\newcommand{\proj}{\mathsf P}

\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research and writing)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Failure of exact dimensionality near the H\"older threshold\par}
\medskip
{\large A one-sided matrix product with slow deviations\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
We construct two strongly separated contracting diffeomorphisms
of three-space whose fair Bernoulli measure has distinct lower
and upper local dimensions almost everywhere. Both dimensions
attain the extreme bounds given by entropy and Lyapunov exponents.
For any $\gamma>1$ we can require the oscillation of the derivative
at distance $2^{-n}$ to be $O_C(2^{-Cn/(\log n)^\gamma})$
for every $C>0$. More generally the cost $n/(\log n)^\gamma$
can be replaced by any nondecreasing $\psi(n)$ with nonincreasing
ratio $\psi(n)/n$ and finite integral $\int_2^\infty
\psi(t)\,dt/t^2$.

The derivative is constructed from a matrix product over fair
bits. The matrix at each step uses only the symbols read so far.
Its contracting line has the same measurability, yet it can
expand for long intervals. With the same modulus of continuity
the probability that the finite-time top exponent is close to
zero can decay arbitrarily slowly along a subsequence, even
when the top exponent is close to its largest possible value.
We turn these intervals into changes of scale by acting on
positive semidefinite matrices. A sum over the entire tree of
extensions enforces separation without losing either limiting
exponent.
\end{abstract}

\begingroup\small
\tableofcontents
\endgroup

\clearpage
\section{Two consequences of rare rotations}\label{s:results}

All logarithms and Lyapunov exponents are in base two. For
a probability $\mu$, write $\mi_\mu(x),\ma_\mu(x)$ for the lower
and upper limits of $\log\mu(B(x,r))/\log r$ as $r\downarrow0$.
The measure is exact dimensional if these are almost surely
equal to the same constant.

Throughout, $\psi:[2,\infty)\to[0,\infty)$ is nondecreasing,
$\psi(t)/t$ is nonincreasing, and
\begin{equation}\label{eq:integral}
                \int_2^\infty\frac{\psi(t)}{t^2}\,dt<\infty .
\end{equation}
In particular $\psi(t)=o(t)$. We impose the following condition
on a function $g$:
\begin{equation}\label{eq:mod}
  \sup_{d(x,y)\le 2^{-n}}\|g(x)-g(y)\|
        =O_C\big(2^{-C\psi(n)}\big)
             \qquad\text{for every }C>0 .
\end{equation}
It is unchanged by constant factors in the distance or
by smooth changes of coordinates on compact subsets, for
bounded functions and the corresponding smooth changes of
frame. For sequences we use distance $2^{-n}$ for agreement
on exactly the last $n$ symbols.

For example one can take, for large $t$,
\begin{equation}\label{eq:iterated}
    \psi(t)=\frac{t}{(\log t)\cdots(\log_{k-1}t)(\log_k t)^\gamma}
       \qquad(k\ge1,\ \gamma>1),
\end{equation}
where $\log_i$ means the $i$-fold iterate and the product
before the last factor is empty for $k=1$.

\subsection{Two contractions}

\begin{theorem}\label{t:main}
For every such $\psi$ there are two $C^1$ diffeomorphisms
$f_0,f_1$ of $\R^3$ with $\sup_{a,x}\|Df_a(x)\|<1$ and
derivatives satisfying \eqref{eq:mod}. Their compact attractor
$E$ satisfies $f_0(E)\cap f_1(E)=\varnothing$. Let
\[
                  \mu=\tfrac12(f_0)_*\mu+\tfrac12(f_1)_*\mu
\]
be the stationary probability. The three Lyapunov exponents
are distinct and negative, and almost everywhere
\begin{equation}\label{eq:extreme}
      \mi_\mu(x)=\frac1{-\lambda_{\rm bot}}
         <\frac1{-\lambda_{\rm top}}=\ma_\mu(x)
\end{equation}
where $\lambda_{\rm bot}$ and $\lambda_{\rm top}$ denote the
least and greatest exponents. The same example near $E$
can be realized in a chart of any closed smooth three-manifold.
\end{theorem}

Brown and Rodriguez Hertz \cite[Theorem 2.12]{BRH} prove exact
dimensionality of ergodic projections for finite systems of
uniformly contracting $C^{1+\alpha}$ diffeomorphisms,
$\alpha>0$. Section 2.12.3 of their paper asks about critical
regularity. For bi-Lipschitz contractions, Baker, Banaji, Feng,
Lai and Xiong \cite[Theorems 1.6 and 6.6]{BBFLX} give examples on
the line, including failure for every ergodic source of positive
entropy. Here the source is fixed to be fair and independent.
For \eqref{eq:iterated}, the oscillation bound \eqref{eq:mod}
implies $O(2^{-n^\alpha})$ simultaneously for all $\alpha<1$.
For independent letters and varying derivatives,
Theorem~\ref{t:main} leaves a gap to the positive H\"older
result, in particular at $\gamma=1$. The obstruction at this
endpoint in Section~\ref{s:closed} concerns the time and probability
budgets of our construction. It does not prove exact
dimensionality there.

The entropy in the numerator of \eqref{eq:extreme} is
Furstenberg entropy. Indeed, on the two disjoint first-level
sets the corresponding pushforward has density two with respect
to $\mu$. Thus both estimates of Mukherjee
\cite[Theorem 2]{Mu} on closed manifolds are attained at once.
For a single negative Lyapunov scale exact dimensionality
already holds at $C^1$ under the moment assumptions of
\cite[Theorem 1]{Mu}.

\subsection{A one-sided product}

Let $(\xi_t)_{t\in\Z}$ be independent fair bits. Set
$A(t)=A(\ldots,\xi_{t-1},\xi_t)$ and $P_n=A(n)\cdots A(1)$,
using Euclidean operator norms. Write
\[
          D=\diag(2,1/2),\qquad
          A(t)=\Rad(\theta(t))D
\]
with $\Rad$ the rotation in the plane. We call the line of
negative exponent the fast line, referring to contraction.

\begin{theorem}\label{t:matrix}
Fix $\psi$ as above, $0<\tau<1/4$ and a sequence $u_n>0$ tending to
zero. There is a real one-sided function $\theta$ satisfying
\eqref{eq:mod} such that the $\SL(2,\R)$ product above has
exponents $\lambda,-\lambda$ with $\lambda>1-\tau$.
The fast line at time $t$ is measurable in the bits through
time $t$ and has no continuous version. For some $n_k\to\infty$
and $\eta_k\downarrow0$,
\begin{equation}\label{eq:slow}
      \bP\left\{ n_k^{-1}\log\|P_{n_k}\|\le\eta_k\right\}
                                                >u_{n_k}.
\end{equation}
\end{theorem}

Gou\"ezel and Stoyanov \cite[Theorem A.3]{GS} proved arbitrarily
slow deviations for continuous cocycles over the two-sided full
shift, for general fully supported ergodic probabilities, with
a threshold of half the top exponent. The small threshold alone
can also be obtained from their proof. At the end of
\cite[proof of Lemma A.4]{GS} the bound is $\exp(7\delta n)$
on a set of mass bounded below independently of $n$ for each
fixed stage and sufficiently small $\delta$. In their iteration
one may first decrease $\delta$ at each stage, then take $n$
large enough that this mass exceeds $u_n$, and keep the earlier
strict bounds by making later perturbations sufficiently small.
Our point in Theorem~\ref{t:matrix} is the simultaneous control of
the one-sided dependence, the modulus and the fixed one-step
singular values as the thresholds tend to zero. The bits are
independent, while the matrices may share a common past. Throughout,
$\|P_n\|\le2^n$. For comparison, their Theorem 1.5 gives
exponential estimates in particular for locally constant
cocycles over this base.

\section{Outline of the construction}\label{s:plan}

The two results have a common source. Typically a certain
vertical line, transported by the product, spends most of its
time close to vertical and contracts. At rare times we change
it by a tiny angle without knowing the next symbols. This
starts a long interval of expansion with substantial probability.
The difficulty is to return to contraction. The longer a change
has been remembered, the smaller the allowed angle of correction.

\subsection{Comparing adjacent lengths of memory}

Compute the line separately with every length of history.
If increasing the length from $n-1$ to $n$ changes the line, call
this a discrepancy of age $n$. It can be removed by a rotation
if the two transported lines are close. A new rotation on a
shorter history is also applied to all longer histories.
When followed by a product of large norm, this common rotation
can make the two older lines very close. Indeed among four
possible angles some move both lines away from the most
contracted input line of the product. The new discrepancy
created at the shorter history will itself have to be removed.

The frequency of rotations and the length of time available
to remove a discrepancy have to be chosen together. A rotation
occurring about once in $T_j$ steps will generally be corrected
on the preceding time scale $T_{j-1}$. The series
\[
                        \sum_j T_{j-1}/T_j
\]
controls the fraction of time spent away from vertical. Typical
rotations can work for lengths comparable with $T_{j-1}$,
so their effect is sufficient to allow corrections of order
$2^{-o(T_{j-1})}$ even at ages somewhat larger than $T_j$.
This gives room for \eqref{eq:mod}. For the base of the induction
we pay for one correction with a fixed finite memory.

Sections~\ref{s:clock}--\ref{s:limit} construct these lines and
give the probability estimates. Section~\ref{s:dev} proves
Theorem~\ref{t:matrix}. It may be skipped for the proof of
Theorem~\ref{t:main}.

\subsection{From lines to a measure}

Consider the action $Q\mapsto AQA^{\mathsf T}$ on symmetric
two by two matrices. The orbit of a positive definite matrix
ordinarily grows at twice the top exponent. During an interval
of strong expansion of the fast line, the normalized matrix
can be brought extremely close to the rank-one matrix on that
line. Project it there exactly and follow the line. Over a much
longer interval the growth rate is now twice the bottom exponent.
Adding a small positive multiple of the identity restores
access to the top exponent. We control the line throughout each
such interval with one fixed length of memory. Sections
\ref{s:matrix}--\ref{s:bounds} give these estimates.

To use the matrices as displacements in a Cantor construction,
we need uniform nesting. A longer word could have missed a
switch to contraction and give a much larger displacement.
We sum over all extensions of each word with exponentially
decreasing weights. Positivity gives nesting. At the depths of
fast contraction it is essential that one and the same interval
works for all extensions of comparable length. In
Sections~\ref{s:tree}--\ref{s:closed} we establish separation,
construct the ambient diffeomorphisms and compute the two
dimensions.

\tocgroup{I. Matrices determined by past symbols}
\section{Scales and markers}\label{s:clock}

We use $a_j\ll b_j$ in this section to mean $a_j/b_j\to0$.
By adding $\sqrt t$ to $\psi(t)$ we can and do suppose that
$\psi(t)\ge\sqrt t$, making the desired bound only stronger.

\subsection{Choosing the scales}

We choose powers of two $M_j\ge2$ satisfying, eventually,
\begin{equation}\label{eq:speed}
  M_j\le j^2,\qquad M_{j+1}\le2M_j,\qquad
                         \sum_j M_j^{-1}<\infty .
\end{equation}
Put $T_j=M_1\cdots M_j$, $q_j=\log T_j$ and
$d_j=\log M_{j+1}$. Fix a small absolute $c>0$, say $2^{-20}$,
and define $L_j=\lfloor cT_{j-1}\rfloor$. At sparse increasing
indices $i_m$ we also require
\begin{equation}\label{eq:slowcap}
     M_{i_m}\le 2^m,\qquad
                u_n<2^{-2m}\ \text{ for every } n\ge L_{i_m},
\end{equation}
for the sequence in Theorem~\ref{t:matrix}.

The following choice will allow for the cost of using long
histories. Set, for $j\ge 4$,
\[
            x_j=\tfrac14 j\log j,\qquad
            a_j=(\log j)\frac{\psi(2^{x_j})}{2^{x_j}}.
\]
The $a_j$ are summable. Indeed $\psi(2^x)/2^x$ is nonincreasing
and integrable by \eqref{eq:integral}, and each $a_j$ is
bounded by a constant times its integral over $[x_{j-1},x_j]$.
Choose a nondecreasing sequence $f_j\ge1$ tending to infinity
with $f_{j+1}\le 2f_j$ and $\sum_j f_j a_j<\infty$, for example
by increasing it by one at successive tails of mass below $2^{-m}$.
For large $j$, take $M_j$ to be the least of
\[
  2^{\lfloor-\log(j^{-2}+f_j a_j)\rfloor},\qquad
  2M_{j-1},\qquad
  2^m\ \text{ if } j=i_m.
\]
Use $M_j=2$ at the finitely many earlier indices. The caps at
$i_m$ can be applied successively as soon as desired after the
second condition in \eqref{eq:slowcap} holds, as $L_j$ uses
only the preceding factors. The reciprocal of $M_j$ is at
most half the preceding reciprocal plus a summable sequence,
so \eqref{eq:speed} holds. In particular $M_j,d_j\to\infty$.
Applying the arithmetic-geometric mean inequality to the first
$j$ reciprocals gives
\[
                  q_j\ge j\log j-O(j).
\]

\subsection{The error budget}

Set $B_j=\min(d_j,f_j^{1/4})$, so $B_j\to\infty$ and
$B_{j+1}\le 2B_j$. With a large absolute $K$ fixed below, put
\begin{equation}\label{eq:lengths}
  r_j=4L_j,\quad R_j=\lceil K T_jd_j\rceil,\quad
  s_j=\lfloor R_j/2\rfloor,\quad \eps_j=2^{-L_j/B_j}.
\end{equation}
Use only levels $j\ge j_0$ for a sufficiently large $j_0$,
keeping the same $T_j$ when increasing $j_0$. A rule about
markers or rotations below $j_0$ is always inactive.
Since $d_j=\log M_{j+1}$ and $B_{j+1}\le2B_j$, we have
\[
 \frac{R_{j-2}}{L_j}=O\left(\frac{K\log M_{j-1}}{cM_{j-1}}\right),
 \qquad
 \frac{L_{j+1}/B_{j+1}}{L_j/B_j}
        =(1+o(1))M_j\frac{B_j}{B_{j+1}}\longrightarrow\infty .
\]
Thus
\begin{equation}\label{eq:order}
   R_{j-2}\ll L_j,\quad r_j\ll R_{j-1}\ll L_{j+1},
           \qquad r_{j+1}<s_j<R_j<r_{j+2}.
\end{equation}
Set
\[
       N_j=\lceil T_jd_jB_j\rceil,\qquad
       H_j=\lceil T_jd_j B_j^2\rceil .
\]
Then $s_j\ll N_j\ll H_j\ll L_{j+2}$ and
\begin{equation}\label{eq:budget}
                    \psi(2H_j)=o(L_j/B_j).
\end{equation}
Indeed $\log(2H_j)\ge q_j\ge x_j$ for large $j$. Using the
nonincreasing ratio, $d_j=O(\log j)$ and $M_j a_j\le1/f_j$,
we get
\[
    \frac{\psi(2H_j)B_j}{L_j}
       \le C_0 M_j d_j B_j^3\frac{a_j}{\log j}
       \le C_1 f_j^{-1/4}\longrightarrow0 .
\]
This is the reason for sampling the integral in steps of
order $\log j$. Polynomial factors in $H_j$ can be absorbed in
$\eps_j^{-\delta}$ for any fixed $\delta>0$. In particular
\begin{equation}\label{eq:tail}
    \sum_{i\ge j}(R_i+3)\eps_i\le\eps_j^{1/2}
\end{equation}
for large $j$, by the growth of $L_i/B_i$.
Any error bounded by a fixed positive power of $\eps_j$
at lengths $2\le n\le2H_j$ is therefore
$O_C(2^{-C\psi(n)})$ for every $C>0$.

\subsection{The four choices}

At integer time $t$ there is a level $j$ marker if the word
\[
                           0\,1^{q_j}0
\]
ends at time $t-2$. The two bits at $t-1,t$ encode a uniform
choice $a(t)$ among $-2,-1,1,2$. At most one level has a
marker at $t$. The probability of the level $j$ marker is
$1/(4T_j)$. Two distinct specified markers at distinct times
have joint probability at most twice the product of their
probabilities. Their defining words are disjoint, share one
terminal zero with the next initial zero, or are incompatible.

In estimating probabilities we often require also $\xi_{t+1}=0$.
Given the marker and this extra zero, the two choice bits
are still free. They affect no other marker or choice used in
the construction. Indeed they lie between two zeros and the
run required for any marker has length greater than two.
A marker using either bit as a choice at another time would
have to end its defining word at $t-3$ or $t-1$, both impossible.
The extra zero is a condition on a trial only. The actual rule
at time $t$ uses no bit after $t$.

\section{Transport and correction}\label{s:transport}

Write $\vs$ for the vertical line. The angle between two
unoriented lines is in $[0,\pi/2]$. We define a line $h_n(t)$
and a real angle $\theta_n(t)$ using just the last $n$ symbols
through time $t$. Set $h_0=\vs$ and $\theta_0=0$. At a given
age $n\ge1$ put
\begin{align}
  \theta_n(t)&=\theta_{n-1}(t)+b_n(t),\qquad
       A_n(t)=\Rad(\theta_n(t))D,\label{eq:rotate}\\
  h_n(t)&=A_n(t)h_{n-1}(t-1).\label{eq:evolve}
\end{align}
These definitions are inductive in $n$. Write $A_0=D$.
At age $n\ge2$ the angle needed to make $h_n(t)=h_{n-1}(t)$
is a rotation $\Delta_n(t)$ from
\[
              D h_{n-1}(t-1)\quad\text{to}\quad D h_{n-2}(t-1).
\]
Use the unique representative in $(-\pi/2,\pi/2]$.
The common rotation by $\theta_{n-1}(t)$ cancels.

Use the first applicable rule below, with active levels only.
\begin{enumerate}
\item At $n=r_j$, if there is a level $j$ marker at $t$, set
$b_n(t)=a(t)\eps_j$.
\item At the one age $n_*=r_{j_0}+3L_{j_0}$ set
$b_n(t)=\Delta_n(t)$ unconditionally.
\item If there is a level $j$ marker at $t-L_j$,
$r_j+L_j<n\le R_j$ and $|\Delta_n(t)|\le\eps_j$,
set $b_n(t)=\Delta_n(t)$. If several levels qualify, take
the same correction once.
\item Otherwise $b_n(t)=0$.
\end{enumerate}
All marker tests here use at most the available $n$ bits.
At $n=1$ only the last rule applies.
The series of rotations converges uniformly to an angle
$\theta(t)$. Indeed each level can contribute at most
$(R_j+2)\eps_j$ to the sum of absolute angles, apart from
the one finite-age correction. By \eqref{eq:tail}, if $n>n_*$
and $R_{j-1}< n\le R_j$, then
\begin{equation}\label{eq:theta}
  \sum_{m>n}|b_m(t)|\le\eps_j^{1/2}
\end{equation}
for large $j$. Thus $\theta$ and $A(t)=\Rad(\theta(t))D$
satisfy \eqref{eq:mod}.

\subsection{Discrepancies}

Write $E_n(t)=\{h_n(t)\ne h_{n-1}(t)\}$ and
$p_n=\bP(E_n(t))$. For $n\ge2$,
\begin{equation}\label{eq:only}
 E_n(t)\ \subset\
 E_{n-1}(t-1)\ \cup\
   \{\text{a level }i\text{ marker at }t\text{ with }r_i=n\}.
\end{equation}
In particular $p_n$ is nonincreasing between the ages $r_i$,
with a possible increase of at most $1/(4T_i)$ there. The
event $E_1$ is empty and $p_{n_*}=0$. For $n\le n_*$ the only
possible source of a discrepancy is the level $j_0$ marker.
In particular, if the unconditional correction at $n_*$ is
nonzero, there was a level $j_0$ marker exactly $3L_{j_0}$
steps earlier. This observation will allow us to count the
unconditional correction among the rare events.

The central estimate will be that $\sum_n p_n$ is small.
All arguments leading to it concern only finite ages.

\section{A block with a uniform chance of correction}\label{s:trial}

Fix an active level $j$ and assume for now that
\begin{equation}\label{eq:hyp}
                         \sum_{n<r_j}p_n\le10^{-5}.
\end{equation}
We work in any block of $T_j$ new bits, conditionally on
an arbitrary past. Probabilistic assertions given a past can
equivalently be read for the product law of the new bits with
that past fixed. Denote $L=L_j$ and let $t$ range over the
middle half of the block.

\subsection{An isolated marker}

Require a level $j$ marker at $t$ and the extra zero at $t+1$.
For the active levels among $j-1,j,j+1$, allow in $[t,t+L]$
only the specified marker at $t$ and its scheduled correction
at $t+L$. This exclusion imposes no test below level $j-1$. By a scheduled correction we mean
the time $L_i$ after a level $i$ marker, whether or not any
angle is changed. When the first active level is among the
three, include also the times $3L_{j_0}$ after its markers.
These conditions involve only bits inside the new block,
since $3L_{j+1}+q_{j+1}+5<T_j/4$ for large $j_0$.

Conditioned on the marker at $t$ and the extra zero, the
probability of exclusions failing is less than $1/100$.
Indeed there are at most $9(L+1)$ tests of other specified
markers, each with conditional probability at most
$1/T_{j-1}$ by Section~\ref{s:clock}. At time $t$ itself
other levels are impossible. We call the resulting event
isolation.

Put $J=R_{j-2}$ if $j-2$ is active, and $J=0$ otherwise.
At any time in this interval, all rotations at ages at most
$R_j$ from levels below $j-1$ have been included by age $J$.
No level above $j+1$ acts there. Consequently, on isolation,
\begin{align}
 A_n(t)&=\Rad(a(t)\eps_j)A_J(t)
                                    &&(r_j\le n\le R_j),\label{eq:start}\\
 A_n(t+v)&=A_J(t+v)
                         &&(J\le n\le R_j,\ 0<v<L).\label{eq:common}
\end{align}
At $t+L$ the same identity holds up to the possible left
rotations of the final correction. In particular any comparison
of the two lines just before applying that correction is
unaffected by the other left rotations at that time.

\subsection{The following product}

Let
\[
                    U=A_J(t+L)\cdots A_J(t+1).
\]
It uses none of the choice bits at this marker on the event
specified above. More precisely, with all other bits fixed
and the marker and extra zero given, changing the choice
cannot change any angle at ages through $J$ at any of these
times. This follows by induction in the age, since the only
change in the rules is a rotation at age $r_j>J$ at time $t$.
Isolation is independent of that choice as well.

With conditional probability at least $9/10$ given the
marker and the extra zero, we have both isolation and
\begin{equation}\label{eq:norm}
                              \|U\|\ge2^{0.8L}.
\end{equation}
To see this, start a new line at time $t$ with age zero,
and at time $t+v$ use $h_v(t+v)$. For $0\le v<L$ its
unconditional probability of being nonvertical is at most
$10^{-5}$ by \eqref{eq:hyp}. It uses only bits after $t$.
Conditioning on the extra zero can at most double this
probability. By Markov's inequality, except with probability
at most $0.002$ the line is vertical at all but $L/100$
of the $L$ times. Its total log growth is at most $-0.98L$,
since each step at a vertical input has log growth $-1$
and any step has log growth at most one. The product carrying
this line has determinant one, hence norm at least $2^{0.98L}$.
On isolation its factors coincide with those of $U$ after
the first $J$ steps, since $L<r_j$. Replacing the first
$J$ factors costs at most $2^{2J}$ in norm ratio.
This proves \eqref{eq:norm}, since $J=o(L)$. We used the
new line only to prove a probability bound. The event of
isolation and \eqref{eq:norm} leaves the choice free.

\subsection{Two incoming directions}

Consider any two lines known at $t-1$ without the choice bits.
The same conclusion holds if they are computed from these
bits as part of a history but do not change with them.
For each of the two lines, take the unit vector along it after
applying $A_J(t)$ and normalizing. Of the four rotations at
most one for each vector puts it within angle $\eps_j/3$
of a least stretched input line of $U$. Hence with conditional
probability at least $1/2$ both unit vectors, after rotation,
are stretched by $U$ by factors at least
\begin{equation}\label{eq:gain}
                    (\eps_j/6)\|U\|\ge 2^{0.7L}.
\end{equation}
We have used $\log(1/\eps_j)=o(L)$. The sine of the final
angle is at most $2^{-1.4L}$ by preservation of area. The
angle is then below $\eps_j$.

Here and below the input lines computed by the age recursion
through $t-1$ are independent of the choice on this event
in the precise sense just described. No marker can be using a
choice at $t-1$ and no marker test through that time reads
$\xi_{t-1}$. The same holds for their limits whenever they
exist.

\begin{lemma}\label{l:block}
There is an absolute $p>0$ with the following two properties
under \eqref{eq:hyp}, for every sufficiently large $j_0$.
\begin{enumerate}
\item Start the block at age $m$ with $r_{j+1}\le m$
and $m+T_j\le R_j$. A discrepancy between ages $m$ and $m-1$
is removed by the end of the block with conditional probability
at least $p$, given the past. If it is absent, it stays absent.
\item Use $s=s_j$ at every step of the block. With conditional
probability at least $p$ there is an isolated marker $t$
as above for which
\[
 \|A_s(t+L)\cdots A_s(t) v\|\ge 2^{0.65L}
\]
for a unit vector on $h_s(t-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first case compare the two input lines, advancing
both ages by one per step. At $t$ both new ages exceed $r_j$.
The greater age at $t+L$ lies in $(r_j+L,R_j]$, so the small
angle forces equality by the correction rule. There is no
birth age between $m+1$ and $m+T_j$ by \eqref{eq:order}.
For the second case use the same line twice. The extra factor
at $t$ costs at most two in the lower bound, and the last
left rotation does not change length.

In either case at a specified $t$ the event just obtained
has conditional probability at least $1/(32T_j)$, including
the marker, the extra zero, isolation, \eqref{eq:norm} and
a good choice. Use $m'=T_j/16$ candidate positions in the middle
half. A pair costs at most $1/(8T_j^2)$ by the two-marker
bound. Even subtracting all ordered distinct pairs leaves
\[
            \frac{m'}{32T_j}-\frac{(m')^2}{8T_j^2}
                         =\frac{3}{2048}.
\]
Thus $p=1/1024$ suffices. The argument conditions only at the
start of each block. Overlapping windows within a block need
no independence.
\end{proof}

\section{Closing the induction}\label{s:induct}

Fix a target $0<\zeta\le10^{-5}$. We claim that $K$ can
be fixed independently of $\zeta$ and then $j_0$ taken
sufficiently large so that
\begin{equation}\label{eq:sum}
                    \sum_{n\ge1}p_n\le\zeta .
\end{equation}
We also obtain
\begin{equation}\label{eq:cut}
     p_{s_j}\le\frac{M_{j+1}^{-20}}{T_{j+1}},
     \qquad
     \sum_j H_j(p_{s_j}+p_{s_j+1})<\infty .
\end{equation}

To see the initial bound, sum \eqref{eq:only} up to the
unconditional correction. The contribution of ages below
$r_{j_0+1}$ is at most $3L_{j_0}/(4T_{j_0})$. All probabilities
between the unconditional correction and the next birth age
are zero. Suppose now that \eqref{eq:hyp} holds at level $j$
and that $p_{r_{j+1}}\le1/T_{j+1}$. The latter bound holds at
$j=j_0$. By stationarity, \eqref{eq:only} and
Lemma~\ref{l:block}(i),
\begin{equation}\label{eq:decay}
 p_{r_{j+1}+v}\le
       \frac{(1-p)^{\lfloor v/T_j\rfloor}}{T_{j+1}}
                \qquad (0\le v\le R_j-r_{j+1}).
\end{equation}
Indeed the discrepancy at the final time requires a discrepancy
at the start of the block and failure to correct it. The former
is measurable in the past. This is why the trial probability
was needed uniformly over initial histories.

There are at least $K d_j/3$ whole blocks by age $s_j$
for all large $j$. Choose $K$ so that
$(1-p)^{K/3}\le2^{-20}$. This proves the first estimate
of \eqref{eq:cut}. No new discrepancy can start at an age
in $(s_j,r_{j+2})$, so this bound persists until the next
possible birth. At that birth it gives
\[
      p_{r_{j+2}}\le
      \frac{M_{j+1}^{-20}}{T_{j+1}}+\frac1{4T_{j+2}}
                          \le\frac1{T_{j+2}},
\]
using $M_{j+2}\le2M_{j+1}$. Summing \eqref{eq:decay}
up to $s_j$, then using the persistent bound, gives
\begin{equation}\label{eq:cost}
 \sum_{r_{j+1}\le n<r_{j+2}}p_n
   \le\frac{T_j}{pT_{j+1}}
        +\frac{r_{j+2}}{T_{j+1}}M_{j+1}^{-20}
   \le \frac{1/p+1}{M_{j+1}} .
\end{equation}
The initial cost and the whole series of these upper bounds
are below $\zeta$ on taking $j_0$ large. Thus every application
of \eqref{eq:hyp} is justified by the earlier estimates.
This proves \eqref{eq:sum}. The last series of \eqref{eq:cut}
converges by \eqref{eq:speed} and $H_j=O(T_j d_j^3)$.

\section{A contracting line determined by the past}\label{s:limit}

By \eqref{eq:sum}, for every $t$ almost surely $h_n(t)$
is eventually constant as $n\to\infty$. Write $V(t)$ for
this limit. Equation~\eqref{eq:evolve} gives
\begin{equation}\label{eq:invariant}
       A(t)V(t-1)=V(t),\qquad
       \bP\{V(t)\ne\vs\}\le\zeta .
\end{equation}
For a line $v$ put $g(v)=\log\|D e\|$ for either unit
representative $e$. Then $|g|\le1$, $g(\vs)=-1$ and
\[
                         \lambda=-\EE g(V(0))\ge1-2\zeta .
\]
Take $2\zeta<\tau$. By the ergodic theorem the exponent on
this line is $-\lambda$. Since the determinant is one, the
multiplicative ergodic theorem identifies the two exponents
as $-\lambda,\lambda$ and $V$ as the fast line. One may also
deduce the norm exponent directly from the triangular estimate
in Section~\ref{s:dev}.

Here are three consequences of the construction.

\begin{lemma}\label{l:coherence}
Almost surely for all sufficiently large $j$, putting $s=s_j$,
\[
               A_s(t)h_s(t-1)=h_s(t)
                \qquad(-2H_j\le t\le 2H_j).
\]
For any deterministic $m_j\to\infty$, almost surely
\begin{equation}\label{eq:read}
 \max_{-m_j\le a\le b\le m_j}
 \left|\sum_{t=a}^{b-1}\big(g(h_{s_j}(t))+\lambda\big)\right|
                                               =o(m_j).
\end{equation}
\end{lemma}
\begin{proof}
The identity holds if $h_s(t-1)=h_{s-1}(t-1)$, so the first
assertion follows by the union bound and \eqref{eq:cut}.
For the second, first use $V$ instead of $h_{s_j}$. Apply the
ergodic theorem forwards and backwards from zero and take
differences of partial sums, whose errors are uniformly
$o(m_j)$ up to $m_j$. For any fixed $k$ and $s_j\ge k$,
the cost of changing the lines on the whole interval is
bounded by twice the sum of the indicators of
$\bigcup_{n>k}E_n(t)$. By the ergodic theorem the upper
limit of this cost divided by $m_j$ is at most
$4\sum_{n>k}p_n$. Send $k$ to infinity.
\end{proof}

\begin{lemma}\label{l:uniform}
With probability one over fresh bits at $1,\ldots,m$ as
$m\to\infty$, uniformly in the initial past and in subintervals
$I\subset[1,m]$ of integers,
\begin{equation}\label{eq:all}
               \log\|A(I)\|\le\lambda |I|+o(m).
\end{equation}
Here $A(I)$ is the product on $I$, last matrix on the left.
The same upper estimate holds almost surely for subintervals
of $[-m+1,0]$, allowing arbitrary symbols before this interval.
\end{lemma}
\begin{proof}
Fix a block length $k$. On blocks aligned at a fixed endpoint,
the average log norm tends almost surely to
$\EE\log\|P_k\|$, by ergodicity of the $k$th power of the
shift. As in \eqref{eq:read} this gives an upper bound
$|I|\,\EE\log\|P_k\|/k+o(m)$ uniformly over the subintervals,
using submultiplicativity and paying at most $2k$ for incomplete
blocks. The argument works from either endpoint. Changing
the initial past changes the value for a fixed block by
$o(1)$ uniformly as its distance from the beginning increases,
by continuity on the compact sequence space. The sum of the
errors is $o(m)$ for fixed $k$. This also gives the assertion
with only the fresh bits sampled, by Fubini. Now
$\EE\log\|P_k\|/k\to\lambda$ by bounded convergence.
\end{proof}

\begin{lemma}\label{l:fresh}
If time zero starts with the vertical line of age zero, then
\begin{equation}\label{eq:fresh}
            \frac1m\sum_{v=0}^{m-1}g(h_v(v))
                         \longrightarrow-\lambda
                  \quad\text{in probability}.
\end{equation}
\end{lemma}
\begin{proof}
Use the ergodic theorem on $V$ and note that the expected
absolute cost of the replacement at $v$ tends to zero,
by \eqref{eq:sum} and stationarity. Take averages.
\end{proof}

\section{Arbitrarily slow deviations}\label{s:dev}

The following argument uses a rare expansion of $V$ and its
subsequent return to contraction. We keep track of that return
so as to estimate the norm of the whole matrix, allowing all
input directions.

\subsection{An excursion starting at a marker}

For $L=L_j$ and time $t$ write
\[
 G_0=0,\qquad
 G_k=\sum_{i=0}^{k-1} g(V(t-1+i)) \quad(k\ge1).
\]
This is log growth from just before step $t$ through $t+k-1$.

\begin{lemma}\label{l:exc}
There exist absolute $C_0$ and $p_0>0$ such that for every
fixed $0<\delta<1/10$ and every sufficiently large $j$,
conditionally on a level $j$ marker at $t$, the following
event has probability at least $p_0$:
\begin{align}
 G_{L+1}&\ge(\lambda-\delta)L,\qquad
       \min_{0\le k\le L+1}G_k\ge-2\delta L,\label{eq:peak}\\
 G_q&\le0\quad\text{for some }L+1<q\le C_0 T_{j-1}.
                                                     \label{eq:valley}
\end{align}
\end{lemma}

\begin{proof}
First require the extra zero at $t+1$, costing a factor two.
The isolation estimate of Section~\ref{s:trial} applies.
On isolation, with conditional exception tending to zero,
\[
                       \log\|U\|\ge(\lambda-\delta/4)L .
\]
Indeed apply Lemma~\ref{l:fresh} to the $L$ new bits after
$t$ and repeat the comparison costing $2J=o(L)$ of
Section~\ref{s:trial}. The one prescribed zero at the start
of the new bits costs at most two in the exceptional probability.
As before, the norm event together with isolation leaves all
four choices free.

We can require that just before $t$ there be no discrepancy
of any age. To see the cost, start at time $t-q_j-4$, just
before the defining word. There the probability of any
discrepancy is at most $\zeta$ by \eqref{eq:sum}, independently
of the conditioning. Between then and $t-1$ the long run of
ones rules out markers except at a bounded number of positions
at the beginning. The probability of any of these markers is
$O(\sum_i 1/T_i)$ by the two-marker bound, with $i$ ranging
over active levels. This requirement also leaves the choice free.
By \eqref{eq:only} all input lines are now vertical.
At $t$ the only possible discrepancy has age $r_j$.

Use the rotation argument of \eqref{eq:gain} on the vertical
input. At least half the choices give the required lower bound
on $G_{L+1}$ since $\log(1/\eps_j)=o(L)$. For this use of $U$
on the actual line, rotations through time $t+L-1$ at ages
above $R_j$ have no additional effect. Indeed there were no
older discrepancies before $t$, and a new one born at level
$i\le j$ cannot pass age $R_j$ by then. We must also exclude
higher level births. More precisely, impose the following
boundary condition:
\begin{equation}\label{eq:bdry}
  \text{no level }i\text{ marker at }t+v
                \quad(1\le v<r_i,\ i\ge j_0).
\end{equation}
This excludes in particular levels above $j$ up to $t+L$.
Its conditional failure probability is at most
$\sum_i r_i/T_i$, by the marker bound including the extra
zero. This sum can be made less than $1/100$ by taking $j_0$
large. The bound applies also if we impose this condition
after estimating the good choices, by subtraction.
The last rotation is immaterial for the growth.

The minimum estimate in \eqref{eq:peak} follows except with
conditional probability tending to zero. In fact the growth
after time $t$ from any $k\ge1$ to $L+1$ is at most
$\lambda(L+1-k)+o(L)$ by Lemma~\ref{l:uniform} on the new bits.
Together these estimates give \eqref{eq:peak} with conditional
probability bounded below, say $1/4$, given the marker and
the extra zero.

To check the return, follow the possible discrepancy born at
$t$. Starting after time $t+L$, apply a fixed number $B$ of
consecutive trials of level $j-1$, with $(1-p)^B<1/100$.
For large $j$ the ages lie between $r_j$ and $R_{j-1}$, since
$R_{j-1}/T_{j-1}= (1+o(1))K\log M_j\to\infty$.
Lemma~\ref{l:block}(i) shows that the discrepancy is removed
by time $t+L+B T_{j-1}$ except with conditional probability
at most $1/100$. This failure estimate is conditional on the
marker and extra zero only, using the uniform estimate at
each block start. We bound the failure probability before
intersecting with \eqref{eq:bdry}, which itself restricts
future bits.

After removal, $V(t+u)=h_u(t+u)$ for all remaining $u$ in
the time under consideration. Indeed any discrepancy created
at $t+v$, $1\le v\le u$, has age $r_i+u-v\le u$ at time
$t+u$ by \eqref{eq:bdry}. All older discrepancies have
disappeared. Thus \eqref{eq:only} proves the assertion.
Put $m=C_0T_{j-1}$ with an integer $C_0>20(B+2)$.
By Lemma~\ref{l:fresh} the sum along the fresh lines of ages
$0,\ldots,m-2$ is at most $-m/2$ except with conditional
probability tending to zero. The change in estimating $G_m$
is at most $1+2(L+B T_{j-1}+1)$, so $G_m<0$. The union of
the exceptional events just estimated still leaves a fixed
positive probability, also after paying for the extra zero.
\end{proof}

\subsection{From an excursion to a small norm}

In orthonormal frames with second axis $V$, the factors during
the excursion are lower triangular, with absolute diagonal
entries $2^{-g},2^g$ and off-diagonal entry at most two in
absolute value. Thus for any $q\ge1$
\begin{equation}\label{eq:tri}
 \big\|A(t+q-1)\cdots A(t)\big\|
          \le(2+2q)\,2^{G_q-2\min_{0\le k\le q}G_k}.
\end{equation}
Indeed the off-diagonal entry is bounded by the sum for
$0\le i<q$ of $2\cdot 2^{G_q-G_{i+1}-G_i}$. Both diagonal
entries are bounded by the exponential on the right.

On the event of Lemma~\ref{l:exc} take the first $q>L+1$
with $G_q\le0$. Then $G_q\ge-1$ and
\eqref{eq:tri} bounds the log norm by
$4\delta L+\log(2+2q)$. Split the range of $q$ into intervals
of $\lfloor\delta L\rfloor$ consecutive integers. The number
of intervals is at most $C/\delta$, with $C$ independent of
$j,\delta$. One interval, ending at $b_j$, has conditional
probability at least $c_1\delta$ of containing such a first
return satisfying the bounds. By stationarity this same
interval works at every position $t$. Put
$n=b_j+\lfloor\delta L\rfloor$. If this event occurs at even
one of the times $1\le t\le\lfloor\delta L\rfloor$, the
$n$-step product contains the entire return product.
The additional factors cost at most $2\delta L$ in log norm.
Thus $\log\|P_n\|\le 7\delta n$ for all sufficiently large $j$.

The expected number of successful positions is at least
$c_2\delta^2 L/T_j$. The total probability of pairs is at
most $C_2(\delta L/T_j)^2$ by the two-marker estimate. As
$L/T_j\to0$, subtraction gives
\begin{equation}\label{eq:rate}
 \bP\{\log\|P_n\|\le7\delta n\}\ge c_3\delta^2/M_j
                \qquad\text{for some }n\ge L_j .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{t:matrix}]
Use the factors from Section~\ref{s:clock}, with the prescribed
sequence $u_n$. By \eqref{eq:slowcap}, at $j=i_m$ we have
$1/M_j\ge 2^{-m}$ and $u_n<2^{-2m}$ for all $n\ge L_j$.
For each
fixed $\delta$ the bound in \eqref{eq:rate} at $j=i_m$
eventually exceeds $u_n$. Taking successively smaller
$\delta$ and successively larger such indices proves
\eqref{eq:slow}.

Finally, if $V$ had a continuous version on the past space,
$g(V)$ would be continuous there. Its averages would have
exponential deviation bounds about $-\lambda$. Indeed
approximate it uniformly by a function on a fixed number
of bits and group its translates into independent residue
classes. But \eqref{eq:peak} gives positive growth on
$L_j+1$ steps with probability at least $p_0/(4T_j)$, and
$\log T_j=o(L_j)$. This contradicts the exponential bound
and proves the assertion.
\end{proof}

\tocgroup{II. A change in the growth of displacements}
\section{A positive matrix on every word}\label{s:matrix}

We now turn to Theorem~\ref{t:main}. Use the construction
of Section~\ref{s:clock}. For this result the extra caps
at the indices $i_m$ are optional.

Identify $\R^3$ isometrically with the space $\Symm$ of real
symmetric two by two matrices with Frobenius norm $|\cdot|$.
Write $Q\succeq0$ for positive semidefiniteness. Then
\[
         |Q|\le\tr Q\le\sqrt2 |Q|,\qquad
    \mathcal L(A)Q=AQA^{\mathsf T}.
\]
The linear map $\mathcal L(A)$ on $\Symm$ has norm $\|A\|^2$,
as can be seen on rank-one matrices. It is orthogonal for
orthogonal $A$. Write $\proj(v)$ for the orthogonal projection
matrix on a line $v$.

Given a finite word $w$, read it \emph{from right to left}.
The first letter read has age one. A new letter $a$ at age
$n$ gives the word $aw$ if the previous word was $w$ of
length $n-1$. At that step $A_n$ uses the $n$ available bits,
most recent on the left. The $s$-bit quantities for $s\le n$
use the first $s$ letters on the left. This convention agrees
with the stationary construction on the time interval
$[-n+1,0]$ for a word
\[
                            w_n=\xi_0\xi_{-1}\cdots\xi_{-n+1}.
\]

\subsection{The rule}

Start with $Q(\varnothing)=I$. Suppose $Q=Q(w)$ has been
formed. The ordinary step is $Q(aw)=\mathcal L(A_n)Q$.
Use a modified step on the intervals
\[
                     s_j<n\le 2H_j ,
\]
which are disjoint on increasing $j_0$ if necessary.
On such an interval abbreviate $s=s_j$, $\eps=\eps_j$
and use $B=A_s$ at the new time $t$.

\begin{enumerate}
\item Start with $Y=Q$. Add $\eps(\tr Q)I$ to $Y$ in either
of the following circumstances:
\begin{itemize}
\item $n=s+1$,
\item $n>N_j$, a level $j$ marker occurs at $t$, and
$Q/\tr Q\ne\proj(h_s(t-1))$.
\end{itemize}
\item Form $Z=BYB^{\mathsf T}$.
\item For $n>N_j$, if
\begin{equation}\label{eq:snap}
              |Z/\tr Z-\proj(h_s(t))|\le\eps ,
\end{equation}
set $Q(aw)=(\tr Z)\proj(h_s(t))$. In all other cases
set $Q(aw)=Z$.
\end{enumerate}
The modified step knows enough symbols for all these tests,
including the $s$ preceding bits. The rules define nonzero
positive semidefinite matrices throughout. For every step,
\begin{equation}\label{eq:rough}
           \tfrac14\tr Q(w)\le\tr Q(aw)\le 8\tr Q(w).
\end{equation}

\subsection{Small errors for all histories}

\begin{lemma}\label{l:error}
There are numbers $e_n\ge0$ satisfying
$e_n=O_C(2^{-C\psi(n)})$ for every $C>0$
such that for every past ending in $aw$ of length $n$,
\begin{equation}\label{eq:error}
        |Q(aw)-\mathcal L(A(t))Q(w)|\le e_n\tr Q(w).
\end{equation}
In the modified intervals one can use $e_n=O(\eps_j^{1/2})$.
Relative to $\mathcal L(A_n)$ the error is identically zero
outside the modified intervals, and is $O(\eps_j^{1/2})\tr Q(w)$
inside.
\end{lemma}
\begin{proof}
On a modified interval, $s>R_{j-1}$ and $s>n_*$ for large
$j_0$. Equation~\eqref{eq:theta} gives
$\|A_s-A(t)\|+\|A_s-A_n\|\le4\eps_j^{1/2}$. The linear
actions obey a constant multiple of this bound. The noise
and the projection each cost $O(\eps_j)\tr Q(w)$ by
\eqref{eq:rough}. Use \eqref{eq:budget} and \eqref{eq:tail}
for the asserted decay, also for ordinary steps.
\end{proof}

\section{One interval works for every input}\label{s:control}

The ability to use a rank-one matrix after a small relative
change is the reason for introducing the positive cone.

\begin{lemma}\label{l:rank}
Let $W\in\SL(2,\R)$, let $v$ be a unit vector,
$\ell=\R Wv$, and $Q\succeq0$ be nonzero. For $\eps>0$ set
\[
           Z=W(Q+\eps(\tr Q)I)W^{\mathsf T}.
\]
Then
\begin{equation}\label{eq:rank}
           |Z/\tr Z-\proj(\ell)|
          \le \left(\frac{2(1+\eps)}{\eps}\right)^{1/2}
                                                \|Wv\|^{-2}.
\end{equation}
\end{lemma}
\begin{proof}
For a unit normal $u$ to $\ell$ we have
$\|W^{\mathsf T}u\|=\|Wv\|^{-1}$ by the area formula.
Consequently
\[
  u^{\mathsf T} Z u\le(1+\eps)(\tr Q)\|Wv\|^{-2},
                \qquad \tr Z\ge\eps(\tr Q)\|Wv\|^2 .
\]
For $S=Z/\tr Z$ one has $\tr(S^2)\le1$, so
$|S-\proj(\ell)|^2\le 2u^{\mathsf T}S u$. This proves the claim.
\end{proof}

\begin{lemma}\label{l:sync}
Almost surely, for all large $j$, the following holds for
$w=w_{H_j}$. For \emph{every} finite word $v$ with
$0\le |v|\le H_j$, the computation of $Q(wv)$ follows the
same rank-one directions $\proj(h_{s_j}(t))$ for
$-H_j+2N_j\le t\le0$. Throughout this interval each further
step multiplies the trace by $2^{2g(h_{s_j}(t-1))}$.
\end{lemma}
\begin{proof}
Use the event of Lemma~\ref{l:coherence} and put $s=s_j$.
Count the steps since the start of $w$, so that the actual
age in the computation for $wv$ is larger by $|v|$.
At steps $N_j+1$ through $H_j$ all ages lie in the second
part of the modified interval, and the same $s$-bit data
are used by all the computations. If the normalized matrix
equals $\proj(h_s)$ at any such time, the equality persists.
Indeed the growth rule is then exact by coherence and no
further noise is added.

In the first $N_j$ of these steps, group the bits into full
blocks of length $T_j$ and apply Lemma~\ref{l:block}(ii).
The probability of no success is at most
$(1-p)^{\lfloor N_j/T_j\rfloor}$, summable by
\eqref{eq:speed} since $N_j/T_j\ge d_jB_j$ and
$B_j\to\infty$. We apply this
estimate unconditionally and intersect the resulting almost
sure event with coherence. Thus there is an isolated marker
with product $W=A_s(t+L_j)\cdots A_s(t)$ stretching a unit
representative of $h_s(t-1)$ by a factor at least $2^{0.65 L_j}$.

For each input still off the prescribed line, noise is added
at this marker. There is no further level $j$ marker through
the end of the product. If \eqref{eq:snap} has not already
held during this interval, Lemma~\ref{l:rank} forces it at the
last step, since $\log(1/\eps_j)=o(L_j)$. The output line
is the required one by coherence. The argument is deterministic
for every input on this same event, with no union bound over
extensions. The rule for the trace follows from the definition
of $g$.
\end{proof}

\section{The two rates on a typical branch}\label{s:bounds}

\begin{proposition}\label{p:bounds}
Almost surely, uniformly over all finite words $v$, one has
\begin{equation}\label{eq:generalbound}
   \left|\log\frac{\tr Q(w_n v)}{\tr Q(v)}\right|
                                       \le 2\lambda n+o(n).
\end{equation}
Moreover
\begin{align}
    \log\tr Q(w_{N_j})&\ge 2\lambda N_j-o(N_j),\label{eq:large}\\
    \log\frac{\tr Q(w_{H_j}v)}{\tr Q(v)}
        &\le-2\lambda H_j+o(H_j)
                         \qquad (|v|\le H_j),\label{eq:small}
\end{align}
with uniform error in the last line.
\end{proposition}
\begin{proof}
Fix a block size $k$. In the computation after the initial
word $v$ has been read, suppose $m$ steps of $w_n$ have been
read. In the next $k$ steps the error relative to the actual
matrices $A(t)$ of the sampled sequence tends to zero with
$m$, uniformly in $v,n$ and the symbols, for fixed $k$.
Indeed the most recent $m$ bits already agree with the sample
and the total age is at least $m$. Use Lemma~\ref{l:error}
with a past extending the actual input word, continuity of
$A$ and \eqref{eq:rough} to telescope the errors. For the
unperturbed block product $U$ and arbitrary nonzero $S\succeq0$,
\[
   \|U\|^{-2}\le
        \frac{\tr(USU^{\mathsf T})}{\tr S}\le\|U\|^2
\]
by determinant one. In particular the lower bound is at least
$2^{-2k}$. The absolute log change of trace over this block
is therefore at most $2\log\|U\|+o_m(1)$, including when
the rules change inside it. Sum over disjoint blocks aligned
at time zero, with bounded cost for fewer than $k$ additional
steps. The ergodic theorem for the $k$th power gives an upper
limit after division by $n$ of $2\EE\log\|P_k\|/k$.
Let $k\to\infty$.

For the larger growth, use the first part of the modified
interval when reading $w_{N_j}$. The first $s_j$ steps cost
at most $O(s_j)=o(N_j)$ in log trace, by \eqref{eq:rough}.
With the noise added before the next step, and $U$ now the
product of the $s_j$-bit matrices in the remaining steps,
the trace is multiplied by at least $\eps_j\|U\|^2$.
By Lemma~\ref{l:coherence} the product contracts its specified
line by $2^{-\lambda N_j+o(N_j)}$. Its determinant is one,
and $\log(1/\eps_j)=o(N_j)$, proving \eqref{eq:large}.

Finally, in \eqref{eq:small} the first $2N_j$ steps of $w_{H_j}$
cost $O(N_j)=o(H_j)$ in log trace. On the remaining steps
apply Lemma~\ref{l:sync} and then \eqref{eq:read} for $m_j=H_j$.
This gives the same bound for all the indicated $v$.
\end{proof}

\tocgroup{III. Contracting diffeomorphisms}
\section{Summing over the tree of extensions}\label{s:tree}

Let $\mathcal W$ be the set of finite binary words including
the empty word. With $0<\beta\le 2^{-12}$ and $0<\rho\ll\beta$
to be chosen small, define a displacement for each word,
\begin{equation}\label{eq:tree}
       X(w)=\rho^{|w|}\sum_{v\in\mathcal W}\beta^{|v|}Q(wv),
                  \qquad d(w)=\tr X(w).
\end{equation}
The series converges absolutely by \eqref{eq:rough}.
The term for the empty extension is always present.
For $a\in\{0,1\}$, positivity and the inclusion of an entire
subtree give
\begin{equation}\label{eq:nest}
  X(w)\succeq(\beta/\rho)X(wa),\qquad
      d(wa)\le(\rho/\beta)d(w).
\end{equation}
In contrast, a letter added on the left corresponds to one
step of the dynamics and gives
\begin{equation}\label{eq:outer}
  (\rho/4)d(w)\le d(aw)\le8\rho d(w),\qquad
   4^{-|w|}\rho^{|w|}\le d(w)\le 4(8\rho)^{|w|}.
\end{equation}
In what follows fix $\rho/\beta<1/100$. For an infinite word
$\omega$ let $w_n=\omega|n$ denote its prefix of length $n$.
Define
\begin{equation}\label{eq:code}
         \pi(\omega)=\sum_{n\ge0}\omega_{n+1}X(w_n),
                    \qquad E=\pi(\{0,1\}^{\N}).
\end{equation}
If two words first differ after $w$, their distance in the
image is between $d(w)/2$ and $2d(w)$. Indeed their first
difference has norm at least $d(w)/\sqrt 2$, and each tail
has norm at most $d(w)(\rho/\beta)/(1-\rho/\beta)$.

\begin{proposition}\label{p:rates}
For almost every fair word, with $a=-\log\rho$,
\begin{equation}\label{eq:rates}
 \liminf_n\frac{-\log d(w_n)}n=a-2\lambda,\qquad
 \limsup_n\frac{-\log d(w_n)}n=a+2\lambda .
\end{equation}
Consequently the image of the fair product measure has lower
and upper local dimensions $1/(a+2\lambda)$ and $1/(a-2\lambda)$
almost everywhere.
\end{proposition}
\begin{proof}
Use $\omega=(\xi_0,\xi_{-1},\ldots)$ as in Section~\ref{s:matrix}.
In \eqref{eq:generalbound} sum over all extensions with their
weights. The constant $\sum_v\beta^{|v|}\tr Q(v)$ is positive
and finite, proving both outer bounds in \eqref{eq:rates}.
The empty extension in \eqref{eq:large} attains the first.
For the second, sum \eqref{eq:small} over $|v|\le H_j$.
For $h>H_j$ the remaining terms before scaling by $\rho^{H_j}$
are bounded in total by
\[
                   2\cdot8^{H_j}\sum_{h>H_j}(16\beta)^h
                                  =o(2^{-2H_j}),
\]
which suffices since $\lambda\le1$.

For $d(w_n)\le r<d(w_{n-1})$ the ball at $\pi(\omega)$ of
radius $r$ contains the cylinder of length $n+1$ and is
contained in the cylinder of length $n-1$, by separation
and \eqref{eq:nest}. Its log mass is $-n+O(1)$.
The two endpoints of this interval of radii give the required
bounds by \eqref{eq:rates}, using the same limits after an
index shift. Taking $r=d(w_n)$ realizes the two limits.
\end{proof}

\subsection{The linear map at each vertex}

For a branch $a\in\{0,1\}$ assign to $w$ the linear map
\[
      B_w^a=\rho\mathcal L(A_{|w|+1}(aw)).
\]
Here the argument $aw$ specifies the available symbols.
Both $\rho^{-1}\|B_w^a\|$ and $\rho\|(B_w^a)^{-1}\|$ are at
most four. Let
\[
  e(w,a)=\frac{|X(aw)-B_w^a X(w)|}{\rho d(w)},\qquad
  l(w,a)=\rho^{-1}\|B_w^a-B_{w^-}^a\|\quad(w\ne\varnothing),
\]
where $w^-$ drops the last letter.

\begin{lemma}\label{l:jets}
Uniformly over the branches and words of length $n$, both
errors are $O_C(2^{-C\psi(n)})$ for every $C>0$.
Moreover by increasing $j_0$ and then taking $\beta$ small,
$\sup_{w,a} e(w,a)$ can be made arbitrarily small, independently
of $\rho$. The linear maps on a ray converge to
$\rho\mathcal L(A(\ldots,\omega_2,\omega_1,a))$.
\end{lemma}
\begin{proof}
The assertion for $l$ and the limit follow from \eqref{eq:theta}.
For $e$, compare terms of \eqref{eq:tree} separately. The
input $wv$ and the shorter input $w$ share their most recent
$n$ letters. After adding the same $a$, Lemma~\ref{l:error}
and the tail of the rotations bound each error in the
unscaled term by $O_C(2^{-C\psi(n)})\tr Q(wv)$.
For this use the monotonicity of $\psi$.
Sum with positive weights and divide by the trace.
For the uniform smallness, the same argument makes the bound
arbitrarily small at $n>n_*$, since all rotation tails there
exclude the single unconditional correction and all errors
from modified steps are uniformly small. At the remaining
finitely many ages the term with $v$ empty has zero error
relative to $B_w^a$. The contribution from nonempty
extensions tends to zero with $\beta$ by \eqref{eq:rough},
and the empty term gives a positive denominator after
cancelling $\rho^{n+1}$.
\end{proof}

\section{Realizing the two diffeomorphisms}\label{s:geometry}

We give the extension explicitly to control the modulus on the
ambient space. There can be a large angle at a fixed finite
depth. A radial change of rotation handles it without a small
angle assumption.

Fix $a$, and suppress the superscript in $B_w^a$.
Let $c_w=\pi(w000\cdots)$, so $c_\varnothing=0$. The
desired affine map near $c_w$ at level $|w|$ is
\[
                        F_w(x)=c_{aw}+B_w(x-c_w).
\]
If $w=ui$, $i\in\{0,1\}$, then
\begin{equation}\label{eq:shift}
 c_w=c_u+iX(u),\qquad
 |c_{aw}-F_u(c_w)|\le e(u,a)\rho d(u).
\end{equation}
Also $B_w B_u^{-1}$ is orthogonal, of the form
$\mathcal L(\Rad(\varphi))$ with $|\varphi|\le\pi/2$.
We can take the angle modulo $\pi$ since the action is
quadratic. In particular $|\varphi|\le C l(w,a)$, as
$\mathcal L(\Rad(\varphi))$ acts on the traceless plane by
an angle of absolute value $2|\varphi|$.

\subsection{One replacement}

Use a smooth radial cutoff $\chi$ on $\Symm$, equal to one
on the ball of radius $1/2$ and zero near and outside the
unit sphere. For a vector $b_0$ with sufficiently small norm
the map
\begin{equation}\label{eq:modify}
   y\longmapsto
     \mathcal L(\Rad(\varphi\chi(y)))y+\chi(y)b_0
                                  =:\Phi(y)
\end{equation}
is a smooth diffeomorphism with uniform Lipschitz bounds
in both directions. Indeed the first summand preserves
radius and has inverse given by $-\varphi$. Compose with
its inverse to reduce the remaining assertion to an identity
map plus a perturbation of Lipschitz constant below $1/2$.
Furthermore
\[
 \|D\Phi-I\|_\infty+\|D^2\Phi\|_\infty
                           \le C(|\varphi|+|b_0|)
\]
by smooth dependence and the fixed support.

Start with $F_\varnothing$. Within the region of the
previous step where the map equals $F_u$, replace it near
$c_w$ by
\begin{equation}\label{eq:replace}
  F_u(c_w)+R\Phi(y),\qquad
  R=\rho d(u)/32,\quad y=B_u(x-c_w)/R,\quad
  b_0=(c_{aw}-F_u(c_w))/R .
\end{equation}
Choose $j_0$ and $\beta$ by Lemma~\ref{l:jets} so that
\eqref{eq:shift} makes $|b_0|$ sufficiently small. The new map
equals $F_w$ for $|y|\le1/2$ and $F_u$ for $|y|\ge1$.
This replacement is supported in the ball of radius $d(u)/8$
about $c_w$ and contains a region of exact agreement with
$F_w$ of radius $d(u)/256$. The two sibling supports are
disjoint since $|X(u)|\ge d(u)/\sqrt 2$.
Take $\rho/\beta<1/2000$. By \eqref{eq:nest}, both child
supports at the next step lie strictly inside the region
of exact agreement, since they extend at most $9d(w)/8$
from $c_w$.

\subsection{The limit}

Make all replacements in order of increasing depth, and
write $f_a^{(n)}$ for the map after level $n$. At every
finite step it is a global diffeomorphism. Indeed within
each affected ellipsoid the affine map is changed by a
diffeomorphism of the image ball equal to the identity near
its boundary. The ellipsoids and their image balls at that
step are disjoint. The derivative and its inverse have bounds
$C\rho$ and $C/\rho$, with $C$ absolute for fixed cutoff.
At each replacement the preceding map there is exactly
affine with the bounds for $B_u$. Hence the constants do
not multiply across levels. Taking $\rho$ still smaller
gives a common contraction factor below one. The bounds
on the inverse derivatives give a uniform lower bound
$c'\rho$ on distance ratios by integrating along segments
in the full target space.

For $n\ge1$ put $G_n=f_a^{(n)}-f_a^{(n-1)}$ and let $b_n'$
be the maximum of $l(w,a)+e(w^-,a)$ at depth $n$. From
\eqref{eq:modify}--\eqref{eq:replace},
\begin{equation}\label{eq:diff}
 \|G_n\|_\infty+\|DG_n\|_\infty\le C\rho b_n',\qquad
 \|D^2G_n\|_\infty\le C\rho b_n'(4/\rho)^n .
\end{equation}
Here we used the lower bound of \eqref{eq:outer}.
By Lemma~\ref{l:jets} the series converges uniformly together
with its first derivatives. The limit $f_a$ retains both
distance bounds. It is a global diffeomorphism, since the
lower bound gives closed image and invertible derivative,
and the image is therefore also open.

To check \eqref{eq:mod} for $Df_a$ at distance $2^{-m}$,
sum the second estimate of \eqref{eq:diff} times $2^{-m}$
up to $n=\lfloor m/(2\log(4/\rho))\rfloor$. This costs
$O(2^{-m/2})$. For the remaining sum use the first estimate
and the bounds for $b_n'$ with a sufficiently large constant
in the exponent. Indeed, for $0<a<1$ and $am\ge2$,
$\psi(n)\ge\psi(am)\ge a\psi(m)$ for $n\ge am$.
The cutoff is proportional to $m$, and we can reserve
a factor $2^{-\psi(n)}\le2^{-\sqrt n}$ for summation. This proves the
modulus on all of $\R^3$.

\subsection{The derivative and the exponents}

The point $c_w$ continues to have image $c_{aw}$ at all
subsequent steps, since the child with last digit zero has
the same centre and target centre. Also $\pi(\omega)$ lies
in the affine core at level $n$ for $w=\omega|n$ by the tail
bound and \eqref{eq:nest}. Taking limits gives
\[
   f_a(\pi(\omega))=\pi(a\omega),\qquad
   Df_a(\pi(\omega))=\rho\mathcal L(A(\ldots,\omega_2,\omega_1,a)).
\]
Consequently $E$ is the attractor. Under fair independent
iteration the matrices used in this derivative identity
are precisely the stationary process of Section~\ref{s:limit}.
The fair coding measure is stationary and ergodic, since its
trajectory with the applied symbols is a factor of the two-sided
Bernoulli shift.

For an $\SL(2,\R)$ product with singular values $u,u^{-1}$,
$u\ge1$, the singular values of its action on $\Symm$ are
$u^2,1,u^{-2}$. This follows by orthogonal changes of basis
and the action on the two diagonal directions and the
off-diagonal direction. Thus the derivative exponents are
\[
           \log\rho+2\lambda,\qquad\log\rho,\qquad
           \log\rho-2\lambda .
\]
Proposition~\ref{p:rates} proves \eqref{eq:extreme}.

\section{Localization and the role of the two scales}\label{s:closed}

The construction gives $f_a=F_\varnothing$ outside a fixed
ball. Write $f_a=F_\varnothing\circ g_a$ where $g_a$ is
the identity off that ball. The linear part of $F_\varnothing$
is $\rho\mathcal L(D)$, positive definite. On a neighbourhood
of $g_a(E)$ realize this linear map by the time-one map
of its real logarithm as a linear vector field, cut off
smoothly outside a large ball. Follow with a translation
realized by a similarly cut off constant vector field.
Use cutoffs equal to one along all the required trajectories.
This produces compactly supported diffeomorphisms agreeing
with the original ones near $E$. Rescale into a coordinate
ball on a closed three-manifold and extend by the identity.
Smooth composition on these compact sets preserves the
derivative bound \eqref{eq:mod}. Distances near the attractor
change by bounded factors, as do norms in the derivative
products by conjugacy at the two endpoints. This completes
the proof of Theorem~\ref{t:main}.

There are two distinct time scales behind the example.
A discrepancy born at age $r_j$ usually survives for at
most order $T_{j-1}$ steps. This accounts for a summable
cost of order $1/M_j$ per level. Yet a single expansion on
just this time scale allows an exponentially small change
in a displacement to send it along the contracting line for
a time of order $T_jd_jB_j^2$. The cost in the derivative is
measured at this much longer time. The ratio of the two
scales is where \eqref{eq:budget} enters.

\subsection{A limitation of the choice of scales}

There is a converse for this particular argument. Suppose
that $M_j\ge 2$, $\sum 1/M_j<\infty$ and
$d_{j+1}\le 2d_j$ eventually, with $T_j$ and $d_j$ as in
Section~\ref{s:clock}. For a nonnegative cost with
$\psi(t)/t$ nonincreasing, even the relaxed requirement
\[
          \psi(T_j d_j)\le C T_{j-1}
                        \qquad\text{for all large }j
\]
forces \eqref{eq:integral}. In fact $U_j=T_jd_j$ tends to
infinity, and $U_{j+1}/U_j=M_{j+1}d_{j+1}/d_j$ eventually
lies between $1$ and $2M_{j+1}$. Consequently
\[
     \int_{U_j}^{U_{j+1}}\frac{\psi(t)}{t^2}\,dt
       \le \frac{\psi(U_j)}{U_j}\ln\frac{U_{j+1}}{U_j}
       \le \frac{C(1+d_j)}{M_jd_j}.
\]
Here $\ln$ denotes the natural logarithm. The last bounds
are summable. Thus simply adjusting the frequencies while
keeping this correction horizon and budget will not reach
$\psi(t)=t/\log t$. Whether exact dimensionality persists
for independently driven systems at the bound
$O(2^{-cn/\log n})$, $c>0$, remains open in this argument.

\medskip
\par\medskip
\noindent\textbf{Formal verification.}
The Lean files verify parts of the rotation recursion, probability
estimates, matrix comparisons and coding bounds. The selection of
scales, ergodic limits, extension to diffeomorphisms and both main
theorems are proved in the text.
\par\medskip
\par\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/31222ab6c3c13ea4542ad1acd637ce486f484194/rare-rotations}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/31222ab6c3c13ea4542ad1acd637ce486f484194/rare-rotations/Routes.lean}{Formal statements}}\par\medskip
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\small
\begin{thebibliography}{9}
\raggedright
\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{BBFLX}
S.~Baker, A.~Banaji, D.-J.~Feng, C.-K.~Lai and Y.~Xiong,
\href{https://arxiv.org/abs/2509.22084}{Distinct dimensions for
attractors of bi-Lipschitz iterated function systems},
arXiv:2509.22084.

\bibitem{BRH}
A.~Brown and F.~Rodriguez Hertz,
\href{https://arxiv.org/abs/2611.41798}{Entropy formula for
Furstenberg entropy: invariance principle and exact dimensionality
of contracting stationary measures}, arXiv:2611.41798.

\bibitem{GS}
S.~Gou\"ezel and L.~Stoyanov,
\href{https://arxiv.org/abs/1610.05547}{Quantitative Pesin
theory for Anosov diffeomorphisms and flows}, arXiv:1610.05547.

\bibitem{Mu}
S.~Mukherjee, \href{https://arxiv.org/abs/2609.10538v2}
{Exact dimensionality of stationary measures for random
diffeomorphisms with all Lyapunov exponents equal and negative},
arXiv:2609.10538v2.

\end{thebibliography}
\endgroup
\end{document}